\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,txfonts,indentfirst}
\usepackage[a4paper,textwidth=15cm,textheight=24cm,centering,headheight=15pt]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage{needspace,xcolor}
\definecolor{ink}{RGB}{17,67,122}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,linktoc=all,
hyperfootnotes=false,pdfauthor={Ziming Wang},
pdftitle={Long-time fourth moments for indefinite quadratic forms of rank two on tori}]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newcommand{\T}{\mathbb T}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\eps}{\varepsilon}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\one}{\mathbf 1}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\dist}{dist}
\newcommand{\Rcal}{\mathcal R}
\newcommand{\Zcal}{\mathcal Z}
\newcommand{\ellp}{\ell_1}
\newcommand{\ellm}{\ell_2}
\title{\bfseries Long-time fourth moments for indefinite\\quadratic forms of rank two on tori}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\begin{document}
\maketitle
\vspace{-1cm}
\begingroup
\renewcommand*\thefootnote{}
\endgroup

\begin{abstract}
For almost every pair of linear forms on $\R^d$, $d\ge4$, the periodic Schr\"odinger
flow with their product as symbol satisfies the scale-invariant fourth moment bound
up to time $N^{2(d-3)/3}$ at frequency $N$. In dimension four this answers Yang's
endpoint question \cite[Section~1.8]{Y} for almost every pair. We also construct
forms with optimal individual approximation exponents and finite projective type
for which every positive time power fails. When all frequency differences have
energy at most $N^{-g}$ in modulus, we characterize the estimate up to time $N^g$
by approximation to the plane of the two normals and determine all possible
ranges of $g>0$.
\end{abstract}

\begingroup
\small
\linespread{0.88}\selectfont
\tableofcontents
\endgroup

\section{Introduction}
\subsection{Background and motivation}
Let $d\ge3$ and let $\ellp,\ellm\in\R^d$ be linearly independent. We consider
the indefinite quadratic form of rank two
$$
 Q(n)=u(n)v(n),\quad u(n)=\ellp\cdot n,\quad v(n)=\ellm\cdot n.
$$
Every real quadratic form with one positive and one negative eigenvalue and
all other eigenvalues zero has this representation, by factoring a difference of squares.
For integers $N\ge2$, write $B_N=[-N,N]^d\cap\Z^d$. With $e(y)=\exp(2\pi iy)$, set
\begin{equation}\label{moment}
\begin{aligned}
 F_f(x,t)&=\sum_{n\in B_N}f(n)e(n\cdot x+tQ(n)),\\
 \mathcal M_Q(N,T)&=\sup_{\|f\|_2=1}
 \int_0^T\int_{\T^d}|F_f(x,t)|^4\dd x\dd t,\quad T\ge1 .
\end{aligned}
\end{equation}
The coefficients are complex. We use normalized Haar measure in space and
Lebesgue measure in time. Translating the time interval modulates the coefficients
and preserves their norm. With $M=N^{d-2}$ we ask for which $g>0$ one has
\begin{equation}\label{positive}
 \mathcal M_Q(N,N^g)\lesssim_{Q,g} M\quad (N\ge2).
\end{equation}
The order $M$ is forced even at $T=1$. For $f=|B_N|^{-1/2}\one_{B_N}$ all phases
are close to zero on $|x|\le c/N$, $0\le t\le c/N^2$ for small $c=c(Q,d)>0$.
The fourth power there is at least a constant times $N^{2d}$.

For diagonal hyperbolic symbols, Bourgain and Demeter \cite{BD} asked how much
irrationality can improve periodic Strichartz estimates. Liu and Zheng
\cite[Theorem~1.1]{LZ} proved the lossless unit-time bound of rational order
for nondegenerate diagonal symbols with equal positive and negative indices.
For indefinite binary forms, Wang \cite[Theorem~1.1]{W} determined the unit-time
norm at each cutoff for $p>4$ and up to small powers for $2\le p\le4$.
On longer intervals the arithmetic of the coefficients already enters
for the Laplacian on rectangular tori, as in Deng, Germain and Guth \cite{DGG}.
Here the null cone is the union of two hyperplanes, and both the normals
and their span affect the fourth moment.

In dimension four, Yang \cite[Sections~1.2 and 1.8]{Y} asks when the
scale-invariant fourth moment estimate extends to a time interval of polynomial
length. His property $W_4(G)$ for the matrix
$G=(\ellp\ellm^{\mathsf T}+\ellm\ellp^{\mathsf T})/2$ is the existence of
a $g>0$ in \eqref{positive}. Indeed the ball and box cutoffs are comparable
after increasing $N$ by a fixed factor and rounding up dyadically. The change
of torus period and time convention sends $(x,t)$ to $(2\pi x,-2\pi t)$.
A bounded number of intervals absorbs the constant in the time length.

To state the rank two problem, write
$$
 L=\operatorname{span}\{\ellp,\ellm\},\quad
 D(z)=\dist(z,L),\quad E(z)=\min_{i=1,2}\dist(z,\R\ell_i).
$$
The normal exponent in \cite[(1.12)]{Y} is
$$
 \mu=\limsup_{\substack{z\in\Z^d\\ |z|\to\infty}}
 \frac{\log(|z|/E(z))}{\log|z|},
$$
with $\mu=\infty$ if either line contains a nonzero integer vector.
We say that $G$ has finite projective type if, after division by a fixed nonzero
entry, the vector $\alpha$ of upper triangular entries satisfies
$$
 \dist_\infty(b\alpha,\Z^{d(d+1)/2})\ge c b^{1-\nu}
 \quad(b\in\N)
$$
for some $c>0$ and finite $\nu\ge2$. This is the condition in \cite[(1.3)]{Y}
when $d=4$.

Suppose $d=4$ and $4/3\le\mu<2$. Yang's Theorem~1.5 gives
$\mathcal M_Q(N,1)\lesssim_\eps N^{2+\eps}$ for every $\eps>0$.
For $4<p<\infty$, his Corollary~1.6 gives the bound $N^{2-6/p}$ for the
$\ell^2$ to $L^p$ norm on intervals of length $N^g$ for some $g>0$ precisely
when $G$ has finite projective type. At $p=4$, Proposition~1.7 of \cite{Y}
requires $g\le(2-\mu)/(\mu-1)$, and Theorem~1.1 there still requires finite
projective type. The question in \cite[Section~1.8]{Y} concerns this remaining
endpoint. The lower limit $4/3$ is attained for almost every pair of normals
\cite[Remark~5.3]{Y}.

\subsection{Main results}
\begin{theorem}\label{metric}
Let $d\ge3$. For Lebesgue almost every pair $(\ellp,\ellm)\in\R^{2d}$,
\begin{equation}\label{metricbound}
 \mathcal M_Q(N,T)\lesssim_Q N^{d-2}
 \quad\left(N\ge2,\quad 1\le T\le N^{2(d-3)/3}\right).
\end{equation}
\end{theorem}
Thus in dimension four the $L^4$ norm is bounded by $C_Q N^{1/2}\|f\|_2$
up to time $N^{2/3}$. The theorem gives a unit-time bound in dimension three.
We do not know the longest possible time interval in \eqref{metricbound}.

For fixed $g>0$, denote by $\Rcal_g$ the estimate \eqref{positive}
with the supremum restricted to coefficients supported in any $S\subset B_N$
satisfying
\begin{equation}\label{flat}
 |Q(n-n')|\le N^{-g}\quad (n,n'\in S).
\end{equation}
The constant must be uniform in $S$. We call such supports flat.
Yang \cite[(1.8) and Theorem~1.4]{Y} obtained a criterion for this restriction
for nonsingular forms of signature $(2,2)$ in terms of rational lines and planes.
For rank two a single product of distances suffices. Say that $L$ has finite
type if $D(z)\gtrsim |z|^{-\kappa}$ for all $0\ne z\in\Z^d$ and some $\kappa>0$.

\begin{theorem}\label{restricted}
Let $d\ge3$. For every independent pair and every $g>0$,
\begin{equation}\label{criterion}
 \Rcal_g\quad\Longleftrightarrow\quad
 \inf_{0\ne z\in\Z^d}|z|E(z)D(z)^g>0 .
\end{equation}
Some positive $g$ satisfies $\Rcal_g$ if and only if $\mu<2$ and $L$ has
finite type. For almost every pair the set of such powers is $(0,d-2)$.
\end{theorem}

In fact the possible sets of restricted powers in each dimension are
$\varnothing$, $(0,b)$ and $(0,b]$ for $0<b\le d-2$
(Proposition~\ref{ranges}). For unrestricted coefficients the product
condition is necessary. In the other direction $\Rcal_b$ with $b\ge1$
gives an unrestricted estimate up to time $N^{2(b-1)/3}$
(Corollary~\ref{transfer}). At $b=d-2$ this recovers the time length of
Theorem~\ref{metric} for explicit algebraic forms. Almost every pair misses
this restricted endpoint, so the transfer alone gives only the shorter
powers in the metric problem.

The distinction between approximation to $L$ and to the two lines already
appears for
$$
 Q(n)=n_1^2-(\sqrt2\,n_2+\sqrt3\,n_3+\sqrt5\,n_4)^2 .
$$
Here $\mu=4/3$, the matrix has finite projective type and there is no nonzero
rational zero. Yet $e_1\in L$ and $\mathcal M_Q(N,T)\gtrsim N^2\sqrt T$.
Section~\ref{examples} also gives examples with the same three properties and
no rational line in $L$ for which all positive powers fail. Whether $\mu<2$
and finite type of $L$ suffice for some unrestricted positive power is left open.

\subsection{Organization}
Section~\ref{unrestricted} counts frequency parallelograms by fixing an edge.
A short dual vector for the resulting sheared box allows us to fix either
diagonal instead. Section~\ref{average} estimates the number of completions
in both ways to prove Theorem~\ref{metric}. Section~\ref{support} derives the
product criterion and its unrestricted consequence. Section~\ref{sharp}
settles the metric range for flat supports. Section~\ref{examples} gives the
counterexamples and the construction of prescribed ranges.

\subsection{Notation}
We use the following conventions.
\begin{itemize}
\item $\T^d=\R^d/\Z^d$, $\N=\{1,2,\ldots\}$ and $\|f\|_2$ denotes the norm
for counting measure. We extend coefficients by zero outside $B_N$.
\item $|\cdot|$ is the Euclidean norm or the measure or cardinality of a set.
We write $|\cdot|_\infty$ for the maximum norm and $\dist_\infty$ for its distance.
\item $X\lesssim Y$ means $X\le CY$, and $X\sim Y$ means both comparisons hold.
Constants may depend on the dimension, the fixed forms and indicated exponents,
independently of $N,T$, the location of the interval and the coefficients.
\end{itemize}

\section{Counting edges and diagonals}\label{unrestricted}
\subsection{Dual coordinates and lattice counts}
After permuting the coordinates we may assume that
$J_0n=(u(n),v(n),y(n))$, $y(n)=(n_3,\ldots,n_d)$, is invertible.
Write $(a_z,b_z,c_z)=J_0^{-\mathsf T}z$, so
\begin{equation}\label{coordinates}
 z\cdot n=a_z u(n)+b_z v(n)+c_z\cdot y(n).
\end{equation}
Throughout this section the constants are uniform under fixed bounds on
$\|J_0\|$ and $\|J_0^{-1}\|$. For a sufficiently large $C\ge2$ depending only
on these bounds and $d$, define
$$
 \Zcal=\{0\ne z\in\Z^d: |a_z|,|b_z|\le CNT,\quad |c_z|_\infty\le C/N\}.
$$
Write $\Zcal^+$ for this set with $2C$ in place of $C$.

\begin{proposition}\label{dual}
Suppose $P\ge T$ and $|a_zb_z|\ge P$ for all $z\in\Zcal^+$. Then
\begin{equation}\label{dualbound}
 \mathcal M_Q(N,T)\lesssim M\left(1+\frac{T}{P}\#\Zcal\right)
 \lesssim M\left(1+\frac{N^2T^3}{P^2}\right).
\end{equation}
\end{proposition}

We first record a counting estimate. Let $c_*=1/100$. If an invertible matrix
$J$ satisfies $|J^{-\mathsf T}z|_\infty>c_*$ for every $0\ne z\in\Z^d$, then
\begin{equation}\label{count}
 \#\{n\in\Z^d:|Jn-w|_\infty\le1\}\lesssim|\det J|^{-1}
 \quad (w\in\R^d).
\end{equation}
Choose $\Phi\ge0$ in the Schwartz class with $\Phi\ge1$ on $[-1,1]^d$
and $\widehat\Phi$ supported in $[-c_*,c_*]^d$. One can take a constant
times the squared modulus of the inverse Fourier transform of a nonnegative
smooth bump supported sufficiently close to zero. With Fourier phase $e(-x\cdot\xi)$,
Poisson summation gives
$$
 \sum_{n\in\Z^d}\Phi(Jn-w)
 =|\det J|^{-1}\sum_{z\in\Z^d}e(-w\cdot J^{-\mathsf T}z)
 \widehat\Phi(J^{-\mathsf T}z)=|\det J|^{-1}\widehat\Phi(0).
$$
Under the hypotheses of Proposition~\ref{dual}, a translated box in the $J_0$
coordinates of half widths $A,B,C_1N$ contains $O(MAB)$ points of $J_0\Z^d$
provided $C_1\ge2$ is fixed and
$$
 AB\ge 1/P,\quad A^{-1},B^{-1}\le CNT.
$$
Indeed the dual coordinates after division by the half widths are
$(Aa_z,Bb_z,C_1Nc_z)$. Were their maximum norm at most $c_*$ for some
$z\ne0$, we would have $z\in\Zcal^+$ and $|a_zb_z|\le c_*^2/(AB)<P$.

\subsection{The parallelogram sum}
\begin{proof}[Proof of Proposition~\ref{dual}]
For comparison, Hu \cite[Section~1.5]{Hu} interchanges edges in counting
rectangles on an elliptic paraboloid. Here the error in the energy equation
sets the width of a sheared box. Its exceptional directions will be counted
by the two diagonals.

Take a nonnegative Schwartz majorant of $\one_{[0,T]}$ with Fourier support
in $[-1/T,1/T]$ and Fourier transform bounded by $O(T)$. The construction
above in dimension one, followed by dilation by $T$, gives such a function.
Expand the fourth power and integrate in $x$. The pair sums of the four
frequencies must agree, so we can write the pairs as $(n,n+h+k)$ and
$(n+h,n+k)$. Their energy difference is
$$
 Q(n)+Q(n+h+k)-Q(n+h)-Q(n+k)=u(h)v(k)+v(h)u(k).
$$
We now take absolute values and write $f$ for the moduli of the coefficients,
with $\|f\|_2=1$. The integral in \eqref{moment} is bounded by $O(T)$ times
\begin{equation}\label{paral}
 \sum_{\substack{n,h,k\in\Z^d\\ |u(h)v(k)+v(h)u(k)|\le1/T}}
 f(n)f(n+h)f(n+k)f(n+h+k).
\end{equation}
By exchanging $h$ and $k$ we can restrict to $|u(k)|\le |u(h)|=A$ at a cost
of at most two. Both edges belong to $B_{2N}$.

For fixed $h,k$ the sum in $n$ is bounded by
$\sum_n f(n)^2 f(n+h)^2$ by Cauchy--Schwarz and translation by $k$.
Since this last quantity sums to one over $h$, all edges $h$ for which
there are $O(M/T)$ choices of $k$ together contribute $O(M/T)$.
This includes $A\le 1/(NT)$, by the preceding box count with half widths
$1/(NT),C_1N,C_1N$, taking $C_1$ large enough that $|v(k)|\le C_1N$.

For $A>1/(NT)$ write $\lambda=v(h)/u(h)$. The admissible $k$ satisfy
$$
 |u(k)|\le A,\quad |v(k)+\lambda u(k)|\le1/(TA),\quad |y(k)|_\infty\le2N .
$$
This box has volume comparable to $M/T$ in the original coordinates.
By \eqref{count} the required bound follows for this $h$ unless there is
a nonzero integer $z$ with $a=a_z$, $b=b_z$ satisfying
\begin{equation}\label{bad}
 |a-\lambda b|\le c_*/A,\quad |b|\le c_*TA,\quad |c_z|_\infty\le c_*/(2N).
\end{equation}
Indeed $a u+b v=(a-\lambda b)u+b(v+\lambda u)$. As
$|a|\le c_*/A+c_*T|v(h)|$ and $A,|v(h)|\lesssim N$, we have $z\in\Zcal$
for our choice of $C$, and hence $ab\ne0$.

Fix such a $z$. The bound on $a-\lambda b$ applied first to $u(h)$ and then
to $u(k)$ gives
\begin{equation}\label{lines}
 |a u(h)-b v(h)|\le c_*,\quad |a u(k)+b v(k)|\le 2c_*.
\end{equation}
For the second inequality the other summand is at most
$|b|\,|v(k)+\lambda u(k)|\le c_*$. Either ordered diagonal fixes a vector
$w=h+k$ or $w=h-k$. In both cases, writing $s=a u(w)+b v(w)$, we obtain
$$
 |2a u(h)-s|\le3c_*,\quad |2b v(h)-s|\le3c_*.
$$
Thus $h$ lies in a translated box of half widths $1/|a|,1/|b|,2N$. The
diagonal and $h$ determine all four vertices. Enlarge the first two half widths
by the factor $\sqrt{|ab|/P}\ge1$. Their product becomes $1/P$, and their
reciprocals are at most $CNT$. The box count gives at most $O(M/P)$ choices.

Apply $2XY\le X^2+Y^2$ to $X=f(n)f(n+h+k)$ and $Y=f(n+h)f(n+k)$.
Each squared product sums to one over all ordered pairs before counting
completions. We conclude that the contribution of each $z$ to \eqref{paral}
is bounded by a constant times the maximal number of completions of either
diagonal, hence by $O(M/P)$. Overcounting when several $z$ work is harmless
by positivity. This proves the first inequality of \eqref{dualbound}.
Two distinct vectors in $\Zcal$ have difference in $\Zcal^+$, so their $a$
coordinates are separated by at least $P/(2CNT)$. If $\Zcal$ is nonempty
then $P\le(CNT)^2$. Counting separated points in $[-CNT,CNT]$ now gives
$\#\Zcal\lesssim N^2T^2/P$ and proves the second inequality.
\end{proof}

\section{The time interval for almost every pair}\label{average}
Let $T=N^{2(d-3)/3}$, $\eta=1/10$ and $P=MN^{-\eta}$. Then $P\ge T$ and
\begin{equation}\label{balance}
 (NT)^2/M=M/T=N^{d/3}.
\end{equation}
With this choice the second bound in \eqref{dualbound} loses $N^{2\eta}$.
We avoid this loss by counting the vectors $z$ and the completions for each
$z$ separately, according to the size of $|a_z b_z|$.

\subsection{Small products}
Write $(u(n),v(n))^{\mathsf T}=U(n_1,n_2)^{\mathsf T}+Vy(n)$.
It suffices to work on bounded parameter regions where $\|U^{-1}\|$
is bounded, taking a countable exhaustion and the finitely many coordinate
permutations. On one such region fix $C$ as in Section~\ref{unrestricted}.
We first prove that for almost every pair, for all sufficiently large dyadic $N$,
the hypotheses of Proposition~\ref{dual} hold.

Write $z=(m,z')$ with $m\in\Z^2$. Then
$$
 (a_z,b_z)^{\mathsf T}=U^{-\mathsf T}m,\quad
 c_z=z'-V^{\mathsf T}U^{-\mathsf T}m .
$$
For $z\in\Zcal^+$ and $N>2C$ we have $0<|m|\lesssim NT$, since $m=0$
would imply $|z'|_\infty<1$. Fix $U,m$ and set $(a,b)^{\mathsf T}=U^{-\mathsf T}m$.
The volume of the set of $V$ for which some $z'$ gives $|c_z|_\infty\le2C/N$
is $O(1/M)$. Indeed $\max(|a|,|b|)\sim|m|$, so in each column, after fixing
one entry, the other can be restricted to $O(|m|)$ intervals of length
$O(1/(N|m|))$ by using the larger coefficient.

The change of variables $U\mapsto U^{-\mathsf T}$ has bounded Jacobian and
inverse Jacobian here. Integration in each row along the direction of $m$
gives a density $O(|m|^{-2})$ for $(a,b)$. In the annulus $|(a,b)|\sim |m|$,
the condition $|ab|<P$ restricts the smaller coordinate to $O(P/|m|)$.
Consequently the total exceptional measure is at most
$$
 \frac{C'}{M}\sum_{0<|m|\lesssim NT}\min(1,P/|m|^2)
 \lesssim \frac{P}{M}\log(2NT).
$$
The sum over dyadic $N$ converges, so Borel--Cantelli proves the assertion.

Group the vectors of $\Zcal$ by dyadic $A,B$ with
$A/2<|a_z|\le A$ and $B/2<|b_z|\le B$. Their sizes lie in the deterministic
range
$$
 P/(CNT)\le A,B\le2CNT.
$$
In a group with $AB<MN^\eta$ the $a$ coordinates have separation at least
$P/(2B)$ by taking differences. This gives $O(1+AB/P)=O(N^{2\eta})$ vectors.
For each one the diagonal count in Section~\ref{unrestricted} costs
$O(M/P)=O(N^\eta)$. The sum over these groups, before multiplying by $T$, is
$O(N^{3\eta}\log^2(2N))=O(M/T)$ by \eqref{balance}.

\subsection{Large products}
\begin{proof}[Completion of the proof of Theorem~\ref{metric}]
For almost every pair, for every sufficiently large dyadic $N$ and every
dyadic $A,B$ in the preceding range with $AB\ge MN^\eta$, there is no
$0\ne j\in\Z^d$ with
\begin{equation}\label{primal}
 |u(j)|\le4/A,\quad |v(j)|\le4/B,\quad |y(j)|_\infty\le4N .
\end{equation}
Indeed $A,B\gtrsim N^{(d-3)/3-\eta}$, so $|j|\lesssim N$ even when $d=3$.
For fixed $j$ integrate along its direction separately in the two rows of
the parameter matrix $(U\ V)$. This gives measure at most $C'/(AB|j|^2)$.
The union over $j$ has measure
$$
 \lesssim\frac{1}{AB}\sum_{0<|j|\lesssim N}|j|^{-2}
 \lesssim\frac{M}{AB}\le N^{-\eta}
$$
since $d\ge3$. We may sum over all $O(\log^2(2N))$ pairs of sizes,
including those with empty groups, and then over dyadic $N$.

On the intersection of the two full measure sets, fix a large product group.
For one $z$ the box for $h$ obtained from \eqref{lines}, before enlargement,
contains at most one lattice point. Two choices would have a nonzero
difference satisfying \eqref{primal}. The same exclusion also counts the
vectors $z$. Apply \eqref{count} with
$$
 J=\diag(A^{-1},B^{-1},(N/C)I_{d-2})J_0^{-\mathsf T},\quad
 J^{-\mathsf T}=\diag(A,B,(C/N)I_{d-2})J_0 .
$$
The group lies in $|Jz|_\infty\le1$, and a nonzero integer vector with
$|J^{-\mathsf T}j|_\infty\le c_*$ would satisfy \eqref{primal}.
Thus there are $O(AB/M)$ vectors in the group. Summing geometrically
over the two dyadic sizes bounds their total contribution to \eqref{paral} by
$$
 C'\sum_{A,B\le 2CNT}\frac{AB}{M}
 \lesssim\frac{(NT)^2}{M}=\frac MT .
$$
Together with the small products and the ordinary edge count, this gives
\eqref{metricbound} after multiplication by $T$. The finitely many smaller
dyadic cutoffs are covered by $\mathcal M_Q(N,T)\le T|B_N|$, by spatial
Parseval and Cauchy--Schwarz. Increasing $N$ to the next dyadic integer
and shortening the time interval proves the assertion for every $N,T$.
\end{proof}

\section{A criterion for flat supports}\label{support}
\subsection{Reduction to central sections}
Fix $g>0$ and $T=N^g$. For $0<A,B\le N$ with $AB=1/T$, define
$$
 K(A,B)=\{n\in\R^d: |u(n)|\le A,\quad |v(n)|\le B,\quad |y(n)|_\infty\le N\}.
$$
We show that $\Rcal_g$ holds if and only if
\begin{equation}\label{central}
 \#(K(A,B)\cap\Z^d)\lesssim M/T
\end{equation}
uniformly in $N,A,B$. The use of sections and small phases here is related
to Yang's proof of Proposition~1.7 in \cite[Section~5.4]{Y}.

If $K$ is an origin-symmetric convex body, the lattice count in any translate
of $C K$ is bounded by a constant times the count in $K$. Indeed, fix an integer
$l>2C$, partition the points by their residue classes modulo $l$ and subtract
a fixed member of each class from the others in that class, including itself.
Division by $l$ gives an injection of each class into $K\cap\Z^d$.

Let $S$ be nonempty and satisfy \eqref{flat}. Denote the ranges of $u$ and
$v$ on $S$ by $A_0$ and $B_0$. If $A_0>0$, choose two points realizing the
extremes of $u$. Each point in $S$ has $u$ distance at least $A_0/2$ from
one of them and hence $v$ distance at most $2/(TA_0)$ from that point.
The two chosen $v$ coordinates differ by at most $1/(TA_0)$. Thus
$A_0B_0\le5/T$, also valid for $A_0=0$. With
$$
 A=\min\{N,\max\{A_0,1/(NT)\}\},\quad B=1/(TA)
$$
we have $A_0\lesssim A$ and $B_0\lesssim B$ since both ranges are $O(N)$.
Consequently $S$ lies in a translate of a fixed dilation of $K(A,B)$.
By \eqref{central} and the counting observation, $|S|\lesssim M/T$.
For normalized coefficients supported on $S$, spatial Parseval and the
bound $\|F_f\|_\infty\le|S|^{1/2}$ give a fourth moment of at most $T|S|$.

Conversely choose $c>0$ small enough that $S=cK(A,B)\cap\Z^d\subset B_N$
by boundedness of $J_0^{-1}$, and $4c^2\le1$. Then \eqref{flat} holds.
The counting observation gives $|S|\sim\#(K(A,B)\cap\Z^d)$ and
$|S+S|\lesssim|S|$. There are at least $|S|^4/|S+S|$ quadruples with equal
pair sums by Cauchy--Schwarz. Since $|Q(n)|\le c^2/T$ on $S$, the exponential
of every resulting energy difference has real part at least $1/2$ for
$0\le t\le c'T$, with $c'>0$ sufficiently small. Therefore the normalized
indicator of $S$ gives a fourth moment at least
$$
 \frac{c'T}{2|S|^2}\frac{|S|^4}{|S+S|}\gtrsim T|S|.
$$
This proves necessity.

\subsection{Eliminating the side lengths and the cutoff}
For $0\ne z\in\Z^d$ write $a=a_z$, $b=b_z$, $H=\max(|a|,|b|)$ and
$C_z=|c_z|_\infty$. We next prove that \eqref{central} is equivalent to
\begin{equation}\label{width}
 W=\max\{|a|A,|b|B,NC_z\}\gtrsim1
\end{equation}
uniformly in $z,N,A,B$. A lower bound on $W$ allows us to dilate the box by
a fixed factor so that the hypothesis of \eqref{count} holds. Its volume
remains comparable to $M/T$, giving \eqref{central}.

For the converse take $z$ primitive. The lattice $\Lambda=z^\perp\cap\Z^d$
has covolume $|z|$ in $z^\perp$. Indeed a basis of $\Lambda$ together with an
integer vector pairing to one with $z$ forms an integer basis of $\Z^d$,
and the last vector has height $1/|z|$ over $z^\perp$.
Write $K(A,B)=S_0[-1,1]^d$ with
$S_0=J_0^{-1}\diag(A,B,NI_{d-2})$. The preimage of $z^\perp$ has normal
$S_0^{\mathsf T}z$. Comparing the volume of a prism with that of its image,
the section Jacobian of $S_0$ is
$$
 |\det S_0|\,\frac{|z|}{|S_0^{\mathsf T}z|}
 \sim\frac{M|z|}{TW}.
$$
The central sections of $[-1,1]^d$ have volumes bounded above and below by
comparison with Euclidean balls. Average the lattice count in a translate
of half the central section of $K(A,B)$ over a fundamental region of $\Lambda$.
Its mean is the volume divided by $|z|$. In a translate attaining at least
the mean, subtract one of the points from all the points. The differences
lie in the central section, so
$$
 \#(K(A,B)\cap\Z^d)\gtrsim M/(TW).
$$
This yields \eqref{width} for primitive $z$ and hence for their multiples.

For $B=1/(TA)$ the first two terms in \eqref{width} move in opposite
directions. Balancing them at $A^2=|b|/(T|a|)$ when possible, and taking
the nearer endpoint otherwise, gives
\begin{equation}\label{opt}
 \min_{1/(NT)\le A\le N}W
 =\max\left\{\sqrt{|ab|/T},H/(NT),NC_z\right\}.
\end{equation}
If either coefficient vanishes the same formula follows by minimizing the
remaining term. When $C_z=0$, the right side tends to zero with $N$,
since $g>0$. In this case $z\in L$, and the infimum in \eqref{criterion}
is also zero.

For $C_z$ sufficiently small and positive, the invertible map $J_0^{-\mathsf T}$
sends the two lines to the first two coordinate axes. Since $|z|\ge1$, we get
$$
 |z|\sim H,\quad D(z)\sim C_z,\quad
 E(z)\sim\max\{\min(|a|,|b|),C_z\}.
$$
If \eqref{width} holds with lower bound $\rho>0$, take
$N=\lfloor c/C_z\rfloor$ for fixed $0<c<\rho$, reducing the threshold on $C_z$
so $N\ge2$. Then $N\sim1/C_z$, and one of the first two terms on the right
of \eqref{opt} is at least $\rho$. Thus
$$
 |z|E(z)D(z)^g\sim\max\{|ab|C_z^g,H C_z^{1+g}\}\gtrsim1.
$$
In reverse, this last bound gives a lower bound on \eqref{opt} whenever
$NC_z<1$ by substituting $N^{-1}>C_z$. For $NC_z\ge1$ the third term suffices.
If $C_z$ is bounded below then both conditions hold since $E(z)\ge D(z)\sim C_z$.
This proves \eqref{criterion}.

\subsection{Existence of a positive power}
Since $D(z)\le E(z)\le |z|$, \eqref{criterion} implies
$$
 D(z)\gtrsim|z|^{-2/g},\quad E(z)\gtrsim |z|^{-1/(1+g)}.
$$
Thus $\mu\le1+1/(1+g)<2$. Conversely if $\mu<2$, choose $0<\delta<2-\mu$.
The definition of $\mu$ gives $|z|E(z)\gtrsim |z|^\delta$, with finitely many
small vectors absorbed since neither line is rational. If $D(z)\gtrsim |z|^{-\kappa}$
as well, take $g=\delta/\kappa$ in \eqref{criterion}.

Finite type of the plane implies finite projective type of $G$. Choose a nonzero
column of the normalized matrix. It belongs to $L$, and a simultaneous approximation
with denominator $b$ and error $e$ in the entries yields an integer column of
length comparable to $b$ within $O(be)$ of $L$ whenever $e$ is small enough.
Hence $e\gtrsim b^{-1-\kappa}$, and one may take $\nu=\max(2,1+\kappa)$.

\subsection{Unrestricted estimates from flat supports}
\begin{corollary}\label{transfer}
If $\Rcal_b$ holds for some $b\ge1$, then
$$
 \mathcal M_Q(N,N^{2(b-1)/3})\lesssim_{Q,b} M .
$$
In every dimension $d\ge3$ there are explicit algebraic examples with $b=d-2$.
\end{corollary}
\begin{proof}
Set $g=2(b-1)/3$ and $T=N^g$. For $z\in\Zcal^+$, $D(z)\lesssim N^{-1}$,
so \eqref{criterion} and \eqref{coordinates} yield
$$
\begin{aligned}
 N^b&\lesssim |z|E(z)\\
 &\lesssim (|a_z|+|b_z|+N^{-1})(\min(|a_z|,|b_z|)+N^{-1})
 \lesssim |a_z b_z|+T .
\end{aligned}
$$
Here $|a_z|,|b_z|\le2CNT$. As $g<b$, we can absorb the $T$ term for large
$N$ and take $P=cN^b\ge T$ in Proposition~\ref{dual}. Now $N^2T^3=N^{2b}$.
At $b=1$ this gives the unit interval.

For the examples let $\theta_1,\ldots,\theta_d$ be the roots of
$$
 p(X)=\prod_{i=1}^d(X-4i)-2 .
$$
The polynomial is Eisenstein at two. At the endpoints of each interval
$[4i-1,4i+1]$ the product has opposite signs and modulus at least
$3^{d-1}>2$, so all $d$ roots are real and distinct.
Let $V$ have rows $(1,\theta_j,\ldots,\theta_j^{d-1})$, and choose
$\ell_1,\ell_2$ to be the first two columns of $V^{-1}$.
For $0\ne z\in\Z^d$ the polynomial $\sum_{k=1}^d z_k X^{k-1}$ is nonzero of
degree less than $d$. The product of its values at all $\theta_j$ is therefore
a nonzero integer, the norm of an algebraic integer. Since $V\ell_j=e_j$
for $j=1,2$, the last $d-2$ entries of $Vz$ are $O(D(z))$.
Of the first two entries, the smaller in modulus is $O(E(z))$ and the larger
is $O(|z|)$. Hence $1\lesssim|z|E(z)D(z)^{d-2}$ as required.
\end{proof}

These forms have no nonzero rational zero. Indeed the $j$th column of $V^{-1}$
consists of the coefficients in ascending order of
$p(X)/((X-\theta_j)p'(\theta_j))$. After multiplication by $p'(\theta_j)$
and reversal, these are monic polynomials in $\theta_j$ of successive degrees
$0,\ldots,d-1$ with rational coefficients, by polynomial division.
They are linearly independent over $\mathbb Q$.
The estimate for $E$ above with $g=d-2$ gives $\mu\le d/(d-1)$.
Dirichlet's simultaneous approximation theorem applied to the $d-1$ ratios
to a nonzero coordinate gives the reverse inequality for each line.

\section{The restricted range for almost every pair}\label{sharp}
\subsection{Powers below the endpoint}
Write $r=d-2$ and choose the normals as independent standard Gaussian vectors.
This law and Lebesgue measure have the same null sets. For $R\le |z|<2R$,
$R\ge2$, $0<\delta\le1$ and $s>0$,
\begin{equation}\label{random}
 \mathbb P\{D(z)\le\delta,\ E(z)\le s\}
 \lesssim(\delta/R)^r\min(1,s/R).
\end{equation}
By rotation invariance the first event has probability equal to the relative
area of a tube of radius $\delta/|z|$ about a fixed two-plane on the unit sphere.
Integrating in the $r$ transverse coordinates bounds this by $O((\delta/R)^r)$.
Conditionally on $L$, each line separately has uniform direction in $L$ by
invariance under rotations in the plane. On the tube the projection of $z$
onto $L$ has length comparable to $R$. The probability that either direction
is within distance $s$ of this projection is at most $C\min(1,s/R)$.

Fix $0<g<r$. On $\delta/2<D(z)\le\delta$, the inequality $|z|E(z)D(z)^g\le1$
implies $E(z)\lesssim R^{-1}\delta^{-g}$ and $R\lesssim\delta^{-1-g}$, using
$D\le E$. The sum of the probabilities over a shell is at most
$$
 C_g R^d(\delta/R)^r R^{-2}\delta^{-g}=C_g\delta^{r-g}.
$$
The sum of these bounds over dyadic $R$ costs a factor $O_g(\log(2/\delta))$,
so the sum over dyadic $\delta\le1$ converges. Almost surely $L$ contains
no nonzero integer vector. Borel--Cantelli then shows that only finitely many
nonzero $z$ give a product at most one, since $D(z)>1$ is harmless.
This proves \eqref{criterion} for the fixed power. Intersecting the full
measure sets for rational $g$ suffices, because on $D(z)\le1$ the product
increases when $g$ decreases.

\subsection{Failure at the endpoint}
Almost surely $L$ is the graph of an $r$ by two matrix $B$ whose law is
absolutely continuous. Indeed, condition on the invertible matrix of the first
two coordinates of the two normals. The remaining entries map invertibly and
linearly to $B$. For the following periodic events it suffices to work with
Haar probability on $B$ modulo one. Fix $0<\eps<1/4$. For each primitive
$m\in\N^2$ consider
$$
 \dist_\infty(Bm,\Z^r)\le\eps |m|^{-2/r}.
$$
Its probability is $(2\eps)^r|m|^{-2}$. The sum diverges. Among pairs in
$\{1,\ldots,X\}^2$ at most $\sum_{k\ge2}(X/k)^2=(\zeta(2)-1)X^2$ are
nonprimitive. Since $2-\zeta(2)>1/4$, removing the square of side $X/2$
still leaves $\gtrsim X^2$ primitive pairs for each dyadic $X\ge2$.

Two distinct primitive positive pairs are linearly independent. Sending a row
of $B$ to its two scalar products modulo one is a surjective homomorphism
of tori and preserves Haar probability. The events are therefore pairwise
independent. A finite count of mean $H>0$ has variance at most $H$ and hence
probability at most $1/H$ of being zero. Letting the last index tend to infinity
in each tail shows that infinitely many events occur almost surely.

With $m'$ nearest to $Bm$, $z=(m,m')$ has $|z|\lesssim_B |m|$ and
$D(z)\le |m'-Bm|$. Thus
$$
 |z|E(z)D(z)^r\lesssim_B |m|^2(\eps |m|^{-2/r})^r=\eps^r.
$$
Taking countably many $\eps$ decreasing to zero excludes $g=r$. A single
frequency excludes $g>r$, since its fourth moment is $N^g$. This completes
the proof of Theorem~\ref{restricted}.

\section{Examples and prescribed time ranges}\label{examples}
\subsection{Failure with good individual normals}
Consider first
\begin{equation}\label{first}
 Q(n)=n_1^2-(\sqrt2\,n_2+\sqrt3\,n_3+\sqrt5\,n_4)^2 .
\end{equation}
The normals are $(1,\pm\sqrt2,\pm\sqrt3,\pm\sqrt5)$ with simultaneous signs.
The independent sign changes in the multiquadratic field show that
$1,\sqrt2,\sqrt3,\sqrt5$ are linearly independent over $\mathbb Q$.
Hence there is no nonzero rational zero. For a line through $(1,\alpha)$,
$$
 \dist((q,p),\R(1,\alpha))\sim |q\alpha-p|,
$$
by applying the linear map $(q,p)\mapsto q\alpha-p$ in one direction and
using the multiple $q(1,\alpha)$ in the other. For distances less than one
and large $|(q,p)|$ we have $|(q,p)|\sim |q|$. Dirichlet's theorem gives
infinitely many simultaneous errors $O(|q|^{-1/3})$. Schmidt's theorem for
algebraic numbers \cite[pp.~1--2, Schmidt's Theorem~1 and its corollary]{Bom}
excludes infinitely many errors below $|q|^{-1/3-\eps}$ for each $\eps>0$,
by the independence just verified. Thus $\mu=4/3$.
The entries $G_{11}=1$ and $G_{23}=-\sqrt6$ ensure finite projective type.
Indeed $|a^2-6b^2|\ge1$ gives $|a/b-\sqrt6|\gtrsim b^{-2}$ for all integers
$a$ and $b>0$ by factoring the difference of squares near $\sqrt6$.

Here $e_1\in L$. More quantitatively, take $n\in B_N$ with $n_1=0$ and
$$
 |\sqrt2\,n_2+\sqrt3\,n_3+\sqrt5\,n_4|\le c T^{-1/2}.
$$
The corresponding real body has three-dimensional volume $\gtrsim N^2/\sqrt T$
by first taking $|n_2|,|n_3|\le c'N$ for small $c'$ and then varying $n_4$.
Averaging over translates of half this body and taking differences gives
at least a constant times $N^2/\sqrt T$ lattice points. They have
bounded doubling, that is, $|S+S|\lesssim |S|$ for the set $S$
of these lattice points, by the residue class argument of Section~\ref{support}.
As $|Q(n)|\le c^2/T$, the normalized indicator test there gives
$\mathcal M_Q(N,T)\gtrsim N^2\sqrt T$.

Let $\lambda=\sum_{j\ge1}10^{-j!}$ and consider
\begin{equation}\label{second}
 Q(n)=(n_1+\lambda n_2)^2-(\sqrt2\,n_2+\sqrt3\,n_3+\sqrt5\,n_4)^2 .
\end{equation}
The last two coordinates of either normal now give simultaneous approximation
to $\sqrt3,\sqrt5$, so $\mu\le3/2$ by the same theorem applied to
$1,\sqrt3,\sqrt5$. The entry $G_{34}=-\sqrt{15}$ gives finite projective type.
The truncations $p_j/q_j$ with $q_j=10^{j!}$ satisfy
$0<q_j\lambda-p_j\le 2q_j^{-j}$. Thus $\lambda$ is transcendental, since
a nonzero integer polynomial $P$ vanishing at $\lambda$ would take nonzero
values of modulus at least $q_j^{-\deg P}$ at all large truncations,
contrary to the mean value theorem. A rational zero must therefore have
$n_2=0$, and the independence of $1,\sqrt3,\sqrt5$ gives $n=0$.

The plane spanned by $(1,\lambda,0,0)$ and $(0,\sqrt2,\sqrt3,\sqrt5)$
contains no nonzero integer vector. The irrational ratio of the last two
coordinates forces them both to vanish, and the irrationality of $\lambda$
then forces the first two to vanish. But $z_j=(q_j,p_j,0,0)$ satisfies
$D(z_j)\le2q_j^{-j}$ with $|z_j|\sim q_j$. The plane has infinite type,
so Theorem~\ref{restricted} excludes all unrestricted positive powers.

One can also arrange $\mu=4/3$ without a rational line in $L$. Keep $\lambda$ and replace
$(\sqrt2,\sqrt3,\sqrt5)$ in \eqref{second} by almost any $(\alpha,\beta,\gamma)$.
Each vector of slopes $(\lambda\pm\alpha,\pm\beta,\pm\gamma)$ depends
invertibly and affinely on the parameters. The two normal exponents are
$4/3$ almost surely, since on bounded sets the event of simultaneous error
less than $q^{-1/3-\eps}$ has measure $O(q^{-1-3\eps})$ for each $q$,
and Dirichlet gives the reverse bound. Likewise $-\gamma^2$ has finite type
almost surely. On a bounded interval the events of approximation by $a/b$
to error $b^{-3}$ have total length $O(b^{-2})$ for fixed $b$, and
$\gamma\mapsto-\gamma^2$ is locally invertible away from zero.
Borel--Cantelli and exclusion of rational values give the uniform lower bound
for this entry. The exceptional parameters giving a nonzero rational zero
lie in a countable union of proper affine hyperplanes. Almost surely
$\beta/\gamma$ is irrational, so the argument for $L$ and $z_j$ is unchanged.

\subsection{Simultaneous approximation with prime denominators}
Without a restriction on denominators, the approximation rates needed below
follow from Bandi and de Saxc\'e \cite[Theorem~2]{BDS}. Their approximation
function for rational points can be taken to be
$q^{-1-\tau}(\log(2q))^{-a}$, which is decreasing and $o(q^{-1-1/m})$
for $\tau>1/m$. Exact approximation gives infinitely many upper bounds
and, with half this function, at most finitely many exceptions to the lower
bound for reduced rationals. These exceptions are absorbed in the constant
since the vector is irrational, and reducing any fraction only increases
the comparison function. Multiplication by $q$ gives the rates for
$\dist_\infty(q\lambda,\Z^m)$. We give an elementary construction that
also selects primes for the upper bound.

\begin{lemma}\label{primes}
Let $m\ge3$, $1/m<\tau<1$ and $a\in\{0,1\}$. There is $\lambda\in\R^m$ with
$$
 \dist_\infty(q\lambda,\Z^m)\gtrsim q^{-\tau}(\log(2q))^{-a}
 \quad (q\in\N)
$$
and with the reverse bound along an infinite sequence of primes.
\end{lemma}
\begin{proof}
Write $\|x\|=\dist_\infty(x,\Z^m)$ and $\psi(q)=c q^{-\tau}(\log(2q))^{-a}$.
Since $m\tau>1$, we may choose $c>0$ so that $\psi(1)<1/16$ and
$\sum_{q\ge1}(2\psi(q))^m<1/2$. Multiplication by $q$ preserves Haar probability,
so the compact set
$$
 K=\{x\in\T^m:\|qx\|\ge\psi(q)\text{ for all }q\in\N\}
$$
has measure greater than $1/2$. For a prime $l$, take $p$ uniformly in
$\{0,\ldots,l-1\}^m$ and independently choose $Y$ uniformly in
$[2\psi(l),4\psi(l)]^m$. Then $X_l=(p+Y)/l$ has an absolutely continuous
law $\nu_l$ and $\|lX_l\|<4\psi(l)$ almost surely. Riemann sums give weak
convergence of $\nu_l$ to Haar probability as $l\to\infty$.

For all sufficiently large $l$, uniformly in $q\in\N$, we have
\begin{equation}\label{primebound}
 \mathbb P\{\|q X_l\|<\psi(q)\}\le (10\psi(q))^m.
\end{equation}
If $q<l$, condition on $Y$. Multiplication by $q$ permutes the residues, so
each coordinate costs at most $2\psi(q)+2/l\le4\psi(q)$ since $l\psi(l)\to\infty$.
For $q\ge l$ let $h=2q\psi(l)/l$. If $l\nmid q$, each coordinate is a uniform
grid point plus an independent uniform variable on $[h,2h]$, modulo one.
Its density at $x$ is bounded by
$$
 \frac{1}{lh}\#\{j\in\Z:x-j/l\in[h,2h]\}\le 1+\frac{1}{lh}\le2
$$
since $lh\ge2l\psi(l)$. This count includes all windings when $h>1$.
If $l\mid q$, only the uniform variable on $[h,2h]$ remains modulo one.
When $h\le1/4$ its distance to an integer is at least $h>\psi(q)$.
Otherwise its density is at most $1+1/h\le5$. Taking products of the
coordinate bounds proves \eqref{primebound}.

For an open box $U\subset(0,1)^m$, let $K_J$ impose only the first $J$
constraints in $K$. The boundary of $U\cap K_J$ has measure zero, so
$\nu_l(U\cap K_J)\to |U\cap K_J|$. By \eqref{primebound},
$$
 \limsup_{l\to\infty}\left|\nu_l(U\cap K)-|U\cap K|\right|
 \le (10^m+2^m)\sum_{q>J}\psi(q)^m .
$$
Letting $J$ tend to infinity gives convergence for $U\cap K$.

Start with $U=(0,1)^m$. Whenever $|U\cap K|>0$, choose a prime larger
than all earlier choices with $\nu_l(U\cap K)>0$. By absolute continuity,
the open set $U\cap\{x:\|lx\|<4\psi(l)\}$ intersects $K$ in positive measure.
Cover it by countably many boxes with closures inside it and diameters less
than half that of $U$. Retain a box with positive intersection with $K$
and repeat. The nested closures have a common point in $K$, and the closure
condition gives the upper bounds at every selected prime.
\end{proof}

\subsection{All restricted time ranges}
\begin{proposition}\label{ranges}
In each dimension $d\ge3$ the possible sets of positive powers satisfying
$\Rcal_g$ are exactly $\varnothing$, $(0,b)$ and $(0,b]$ for $0<b\le d-2$.
\end{proposition}
\begin{proof}
The range is downward closed by \eqref{criterion} on $D(z)\le1$, and a
single frequency forces $g\le m=d-2$. The algebraic example of
Corollary~\ref{transfer} gives $(0,m]$. For the remaining constructions
fix $\lambda\in\R^m$, write $\widetilde\lambda=(\lambda,0)$ and
$n'=(n_2,\ldots,n_d)$. Consider
$$
 Q(n)=(n_1+\widetilde\lambda\cdot n')^2-(\xi\cdot n')^2 .
$$
We prove that for almost every $\xi\in\R^{m+1}$, simultaneously for $0<g<m$,
\begin{equation}\label{oned}
 \Rcal_g\quad\Longleftrightarrow\quad
 \inf_{q\in\N} q^2\dist_\infty(q\lambda,\Z^m)^g>0 .
\end{equation}

For $z=(q,p,s)$ with $q,s\in\Z$ and $p\in\Z^m$ set $w=(p-\lambda q,s)$.
The shear $z\mapsto(q,w)$ sends the plane to $\R\times\R\xi$ and the lines to
$\R(1,\pm\xi)$. Uniformly on each fixed annulus $0<c_1\le|\xi|\le C_1$,
$$
 D(z)\sim\dist(w,\R\xi),\quad E(z)\sim\min_\pm|w\pm q\xi|.
$$
For the second comparison use the point of first coordinate $q$ on each
line and the bounded linear maps $(q,w)\mapsto w\pm q\xi$ vanishing there.

First consider $s\ne0$ and a shell $R\le |z|<2R$, so $1\le |w|\lesssim R$.
For fixed $0<g<m$ suppose $\delta/2<D(z)\le\delta\le1$ and
$|z|E(z)D(z)^g\le1$. Then $E(z)\lesssim R^{-1}\delta^{-g}$ and
$R\lesssim\delta^{-1-g}$. If $E(z)\le cR$ for sufficiently small $c$,
we have $|q|\sim |w|\sim R$ since $|q|+|w|\sim R$ and
$\left||w|-|q||\xi|\right|\lesssim E(z)$. The directions of $\xi$
lie in two caps of measure $O((\delta/R)^m)$ each, and its radius varies
over an interval of length $O(\min(1,R^{-2}\delta^{-g}))$. The measure
summed over this shell is at most
$$
 C R^{m+2}(\delta/R)^m R^{-2}\delta^{-g}=C\delta^{m-g}.
$$

If $E(z)>cR$, then $R^2\lesssim\delta^{-g}$. Group by dyadic sizes
$U\le |w|<2U$. There are $O(R)$ choices of $q$, and for each one the
coordinates of $(p,s)$ range over intervals of length $O(U)$.
Using just the angular bound, the total measure in the shell is at most
$$
 C\sum_{1\le U\lesssim R} R U^{m+1}(\delta/U)^m
 \lesssim R^2\delta^m\lesssim \delta^{m-g}.
$$
There are $O_g(\log(2/\delta))$ possible dyadic $R$, so we can sum over
dyadic $\delta\le1$. For each of the countably many $w$ under consideration,
the set of $\xi$ parallel to $w$ is null since $w\ne0$. Discarding these
sets and applying Borel--Cantelli gives a positive lower bound in
\eqref{criterion} over $s\ne0$. As in Section~\ref{sharp}, use rational $g$
and monotonicity on $D(z)\le1$, then exhaust by countably many annuli.

For $s=0$ exclude $\xi_{m+1}=0$. The subspace $s=0$ makes a positive angle
with each of the two lines, and in the $w$ coordinates it makes a positive
angle with $\R\xi$. Thus $E(z)\sim |z|$ and $D(z)\sim|p-\lambda q|$.
When $q=0$ and $z\ne0$ the product has a fixed positive lower bound.
For $q\ne0$ use $|z|\ge|q|$ and, in the opposite direction, choose nearest
integers $p$ to obtain $|z|\lesssim_\lambda |q|$. This proves \eqref{oned}.
The same vectors give necessity at $g=m$.

For $0<b\le m$ and $b\le2$, set $\tau=2/b\ge1$. Take
$\lambda=(\alpha,0,\ldots,0)$ with $\alpha$ given by an infinite simple
continued fraction. For $a\in\{0,1\}$ choose the digit after the $j$th
convergent $p_j/q_j$ to be $\lceil q_j^{\tau-1}(\log(2q_j))^a\rceil$.
The recurrence gives $q_{j+1}\sim q_j^\tau(\log(2q_j))^a$.
For completeness the successive errors $q_j\alpha-p_j$ alternate in sign,
with absolute values between $(q_{j+1}+q_j)^{-1}$ and $q_{j+1}^{-1}$
by the continued fraction tail formula. Since consecutive convergents have
determinant of modulus one, write
$(q,p)=k(q_j,p_j)+l(q_{j+1},p_{j+1})$ with integers $k,l$.
For $0<q<q_{j+1}$ either $l=0$ or $k,l$ are nonzero of opposite signs.
In both cases $|q\alpha-p|\ge |q_j\alpha-p_j|$. Hence on
$q_j\le q<q_{j+1}$ the minimum in \eqref{oned} is comparable to
$$
 q_j^2 q_{j+1}^{-g}\sim q_j^{2-\tau g}(\log(2q_j))^{-ag}.
$$

For $2<b\le m$ take $\tau=2/b$ in Lemma~\ref{primes}, since
$1/m<\tau<1$ and $m\ge3$. The expression under the infimum in \eqref{oned}
is then bounded below by a constant times $q^{2-\tau g}(\log(2q))^{-ag}$,
with a matching upper bound along the selected primes.
In both constructions this quantity tends to infinity for $g<b$ and
to zero for $g>b$. At $g=b$ it equals one for $a=0$ and tends to zero
for $a=1$. This gives $(0,b]$ and $(0,b)$ when $b<m$. At $b=m$ use $a=1$
to exclude the endpoint by necessity alone. Finally, a Liouville number
in the first coordinate of $\lambda$ and zeros in the others give the
empty set. In each case $\lambda$ is fixed before choosing $\xi$.
\end{proof}

\Needspace{4\baselineskip}
\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.


\begin{thebibliography}{99}\raggedright
\small
\bibitem{BDS} P. Bandi and N. de Saxc\'e, Hausdorff dimension and exact approximation
order in $\R^n$, Ann. Sci. \'Ec. Norm. Sup\'er. (4) {\bf 58} (2025), 831--853.

\vspace{-0.3cm}

\bibitem{Bom} E. Bombieri, Simultaneous approximations of algebraic numbers,
in \textit{S\'eminaire Bourbaki 1971/72}, Exp.~400, Lecture Notes in Math., 317,
Springer, Berlin, 1973, 1--20.

\vspace{-0.3cm}

\bibitem{BD} J. Bourgain and C. Demeter, Decouplings for curves and
hypersurfaces with nonzero Gaussian curvature, J. Anal. Math. {\bf 133} (2017), 279--311.

\vspace{-0.3cm}

\bibitem{DGG} Y. Deng, P. Germain and L. Guth, Strichartz estimates for the
Schr\"odinger equation on irrational tori, J. Funct. Anal. {\bf 273} (2017), 2846--2869.

\vspace{-0.3cm}

\bibitem{Hu} X. Hu, Discrete fourth moments on elliptic paraboloids and incidences
with rich flats, hexagon:2612.03070v3.

\vspace{-0.3cm}

\bibitem{LZ} B. Liu and X. Zheng, Symmetric hyperbolic Schr\"odinger equations
on tori, arXiv: 2604.00403v1.

\vspace{-0.3cm}

\bibitem{W} Z. Wang, Hyperbolic Strichartz estimates at each scale on the two-torus,
hexagon:2612.12197v1.

\vspace{-0.3cm}

\bibitem{Y} K. Yang, Long-time Strichartz estimates for quadratic forms on
four-dimensional tori with an application to the growth of Sobolev norms for the
cubic Schr\"odinger equation, arXiv: 2612.30487v1.
\end{thebibliography}
\end{document}